\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=6.05in,top=1in,bottom=1in,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{174962}
\usepackage[colorlinks=true,allcolors=ink,pdfdisplaydoctitle=true,
 pdftitle={Shorter permutation-invariant quantum codes for five through twelve errors},
 pdfauthor={Dylan Souvage},pdfsubject={Quantum error correction}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\HH}{\mathcal H_n}
\newcommand{\CC}{\mathcal C}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\tl}{\operatorname{tl}}
\newcommand{\SU}{\mathrm{SU}(2)}

\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}
\newcommand{\anc}[1]{\texttt{#1}}
\newcommand{\zbase}{https://yuxuanzhang1995.github.io/agentic-research/}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Shorter permutation-invariant quantum codes\\[4pt]
for five through twelve errors\par}
\vspace{9pt}
{\large Dylan Souvage}\\[3pt]
School of Information, University of California, Berkeley\\[2pt]
\href{mailto:dsouvage@berkeley.edu}{dsouvage@berkeley.edu}
\end{center}

\begin{abstract}
We construct permutation-invariant codes encoding one qubit and correcting
$r$ arbitrary qubit errors for each $5\le r\le12$. Their lengths are
$85,121,161,207,259,319,383,453$, respectively. Integer certificates
locate exact solutions of the error-detection equations and prove that
each distance is exactly $2r+1$. For odd lengths and code planes invariant
under time reversal, full row rank of the reduced equations implies
$2n\ge 3r(2r+1)+5$. All eight examples attain the least odd length
allowed by this bound. We also show that the 85- and 259-qubit examples
are locally unique up to collective rotations among all symmetric code
planes of the same length and at least the same distance. The minimum
length without the rank and symmetry assumptions remains undetermined.
\end{abstract}

\section{Results}
A qubit encoded symmetrically in 85 physical qubits can survive five
arbitrary errors, even when the affected sites are unknown. The same code
can survive the erasure of any ten specified sites. Our starting point
was a question about the length of such codes. Bond et al.~\cite{Bond}
proposed $b_r=3r^2+3r+1$ for the minimum length correcting $r$ errors.
Zhang's 59-qubit example at $r=4$ already disproves that proposal
\cite{Z59}. The next eight values of $r$ also admit shorter codes.

\begin{theorem}\label{thm:main}
For every row of Table~\ref{tab:lengths}, there exists a two-dimensional
subspace of $\Sym^n(\C^2)$ with exact distance $d=2r+1$.
\end{theorem}

\begin{table}[h]
\centering\small
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Arbitrary errors $r$ &5&6&7&8&9&10&11&12\\
Distance $d$ &11&13&15&17&19&21&23&25\\
\midrule
Length $n$ &\bfseries 85&\bfseries 121&\bfseries 161&\bfseries 207&\bfseries 259&\bfseries 319&\bfseries 383&\bfseries 453\\
Earlier codes \cite{Zfinite} &91&127&169&217&271&--&--&--\\
Proposed $b_r$ \cite{Bond} &91&127&169&217&271&331&397&469\\
\bottomrule
\end{tabular}
\caption{Lengths for one logical qubit. A dash indicates that the cited
list ends at nine errors. The last row is a formula for comparison.}
\label{tab:lengths}
\end{table}

The lengths in the third row are certified upper bounds on the global
minimum. The lower bound in Section~\ref{sec:rank} applies to regular
solutions in a specific family. Section~\ref{sec:local} treats local
uniqueness without requiring nearby codes to stay in that family.

\newpage
\section{Symmetric codes and time reversal}
Let $\HH=\Sym^n(\C^2)$ be the subspace fixed pointwise by every
permutation of the $n$ tensor factors. A word in $\HH$ has the form
\[
  \ket{a}=\sum_{x\in\{0,1\}^n} a_{|x|}\ket{x},\qquad
  \langle a\mid c\rangle=\sum_{j=0}^n\binom nj\overline{a_j}c_j .
\]
Thus $a_j$ is the amplitude of \emph{each string} of weight $j$. Its
coordinate in the orthonormal Dicke basis is $\sqrt{\binom nj}\,a_j$.

A plane $\CC\subset\HH$ detects an operator $E$ if the compression of
$E$ to $\CC$ is scalar. The distance is the least number of sites
supporting an undetected operator. Detection on every set of $t=2r$
sites suffices to correct $r$ arbitrary errors by the Knill--Laflamme
criterion \cite{KL}, since products of two errors of weight at most $r$
have support of size at most $2r$. For erasures on a fixed set of $t$
sites the corresponding products all act on that same set.

\paragraph{Choice of the second word.}
Assume $n$ is odd. With $Y$ the Pauli matrix and $K$ complex conjugation
in the computational basis, set
\[
 T=(-iY)^{\otimes n}K,\qquad
 b_j=(-1)^{n-j}\overline{a_{n-j}},\qquad V(a)=(\ket a,\ket b).
\]
Here $\ket b=T\ket a$. The antiunitary $T$ squares to $-I$, so
$\langle a\mid b\rangle=0$ and the two norms agree. Thus any nonzero
$a$ specifies a plane, and every $T$-invariant plane arises this way.
The action of $T$ commutes with collective $\SU$ rotations.

\paragraph{Relation to earlier constructions.}
Aydin, Alekseyev and Barg \cite{AAB} construct families of
permutation-invariant codes. Bond et al.~\cite[Conjecture 3.1]{Bond}
study numerical solutions with additional symmetries. Zhang
\cite{Zfinite,Z59} gives finite existence certificates, including a
four-error construction in which the first word uses only weights
divisible by three. We retain time reversal and the use of a contraction
test. We allow the real and imaginary parts of the first word to vary
at \emph{every} weight. Section~\ref{sec:turn} gives one reason why
imposing extra rotations can force a length penalty at a regular solution.

\paragraph{Two optical modes.}
Identify the $j$th Dicke vector with the number state $\ket{j,n-j}$,
as in the two-mode setting of \cite{GMSJ}. After removing $u$ photons
from mode one and $s-u$ from mode two, the coefficient of
$\ket{k,n-s-k}$ is
\[
  \sqrt{\frac{n!}{(n-s)!}}\sqrt{\binom{n-s}{k}}\,a_{k+u}.
\]
This follows by multiplying the two falling factorials into the Dicke
normalization. Equal loss totals give the matrix elements below,
up to a common factor. Different totals land in orthogonal sectors.
The codes therefore correct the span of all annihilation monomials of
total degree at most $2r$.

\newpage
\section{Reducing the detection equations}\label{sec:eq}
Fix $t=2r<n$. For $0\le u,v\le t$ define
\[
 G_{uv}(a,c)=\sum_{k=0}^{n-t}\binom{n-t}{k}
                   \overline{a_{k+u}}c_{k+v}.
\]
For strings $x,y$ of length $t$ with weights $u,v$, this equals
$\langle a|(\ket x\langle y|\otimes I)|c\rangle$. Indeed, the last
$n-t$ bits must be identical on the two sides, and their weight is $k$.
Put
\[
 D_{uv}=G_{uv}(a,a)-G_{uv}(b,b),\qquad C_{uv}=G_{uv}(a,b).
\]
All these quantities vanish precisely when the plane detects every
operator on the first $t$ sites. The other off-diagonal entry follows
by taking adjoints. Permuting sites and padding with identities gives
all supports of size at most $t$.

\begin{lemma}\label{lem:rows}
It suffices to take $u+v<t$. Keep both real components of $C_{uv}$.
For $D_{uv}$ keep only $u\le v$, using just the real part if $u=v$.
The resulting map $F$ has $M=3r(2r+1)$ real quadratic components.
\end{lemma}
\begin{proof}
Changing $k$ to $n-t-k$ and substituting the formula for $b$ gives
\[
 D_{uv}=-(-1)^{u+v}D_{t-v,t-u},\qquad
 C_{uv}=-(-1)^{u+v}C_{t-v,t-u}.
\]
For example, in the cross term the two conjugated factors exchange
places under this change, and the ratio of the two signs is
$(-1)^{n-u-v}$. Since $t$ is even, both arrays vanish on $u+v=t$.
The region $u+v<t$ has
$L=t(t+1)/2$ ordered pairs. Hermiticity joins the two $D$ entries
at transposed indices, giving $L$ real components. The cross terms
give $2L$ more.
\end{proof}

\paragraph{An equivalent system with rotations visible.}
For a Hermitian matrix let $\tl$ denote its traceless part. Take
\begin{equation}\label{eq:pauli}
 G(a)_P=\tl\!\left(V(a)^\dagger P V(a)\right)
\end{equation}
for one Pauli product $P$ for each triple of counts of $X,Y,Z$ summing
to $t-1$. There are $L$ such triples, each contributing three real
entries. Even-weight products commute with $T$ and have scalar
compression in this frame. Indeed their diagonal entries agree and
antiunitarity with $T^2=-I$ forces the cross entry to vanish.
For smaller odd weights use two unused sites and insert
$XX+YY+ZZ=2\,\mathrm{SWAP}-I$, which acts as identity on $\HH$.
Iteration raises the tested weight to $t-1$.

Matrix units and Pauli products span the same complex operator space.
After taking real and imaginary parts the reductions on both sides
are linear identities valid for every $a$. Hence $F$ and $G$ span the
same real quadratic forms and their derivatives have equal rank.

\newpage
\section{A finite certificate for an exact code}\label{sec:cert}
A small residual by itself cannot distinguish a very good approximation
from a system with an exact zero. We use it to locate a small cube
and prove that a Newton step with a fixed preconditioner contracts
the whole cube.

Set $m=n+1$, $s_j=\lfloor\log_4\binom nj\rfloor$ and write
\[
 a_j=2^{-s_j}(z_j+i z_{m+j}),\qquad z\in\R^{2m}.
\]
For each row of Table~\ref{tab:lengths}, the accompanying file
\anc{spin-$n$.json} specifies an integer vector $p$ and $M$ distinct
indices. Let $U$ insert $h\in\R^M$ into these coordinates with zero
elsewhere. We restrict $F$ from Lemma~\ref{lem:rows} to
\[
 z=2^{-320}p+Uh,\qquad \norm{h}\le \rho=2^{-120}.
\]
The largest absolute component of $p$ exceeds $2^{200}$ in every file.
No point of the cube gives the zero word. Using the chosen coordinates
write the restricted system as $f(h)=e+Jh+Q(h,h)$, with $Q$ bilinear.

\begin{lemma}\label{lem:box}
Use the maximum norm and its induced matrix norm. Let $B$ bound
the sum of absolute coefficients in each row of $Q$, and let $R$ be
a real square matrix. If
\begin{equation}\label{eq:tests}
 \frac{\norm{Re}}{\rho}<\tfrac14,\quad
 \norm{I-RJ}<\tfrac14,\quad 2\rho\norm R B<\tfrac14,
\end{equation}
then $f$ has exactly one zero in the cube and its derivative there
is invertible.
\end{lemma}
\begin{proof}
For $\Phi(h)=h-Rf(h)$, expand the quadratic difference as
$Q(h-k,h)+Q(k,h-k)$. The last two tests bound the Lipschitz constant
of $\Phi$ on the cube by a number below $1/2$. The first test gives
$\norm{\Phi(0)}<\rho/4$. Thus $\Phi$ maps the closed cube into itself
and has a unique fixed point. Since $\norm{I-RJ}<1$, the product
$RJ$ and hence $R$ are invertible, making this fixed point a zero of $f$.
The same estimates give $\norm{I-RDf(h)}<1/2$ throughout the cube.
\end{proof}

\paragraph{Integer arithmetic.}
Let $S=2\max_j s_j$. Scaling each quadratic by $2^S$ makes its
coefficients integral, since $s_j=s_{n-j}$. Evaluation at $p$ gives
$2^{640+S}e$ and differentiation there gives $2^{320+S}J$ in the free
columns. The checker constructs $2^{144}R$ by fixed-point elimination.
It then tests the three bounds by integer multiplication and comparison.
Only the checked inequalities matter, so rounding during elimination
does not require an error estimate. For $B$ it sums absolute coefficients
before restricting to the selected columns, which can only enlarge
the bound.

\newpage
\section{Distances and the length bound}\label{sec:rank}
\begin{table}[h]
\centering\small
\setlength{\tabcolsep}{9pt}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$r$ & $n$ & $M$ & Offset & Defect & Nonlinear term & $q$\\
\midrule
5 & 85 & 165 & $-201$ & $-116$ & $-93$ & 0\\
6 & 121 & 234 & $-201$ & $-111$ & $-88$ & 3\\
7 & 161 & 315 & $-198$ & $-105$ & $-84$ & 2\\
8 & 207 & 408 & $-198$ & $-101$ & $-80$ & 1\\
9 & 259 & 513 & $-198$ & $-95$ & $-73$ & 0\\
10 & 319 & 630 & $-201$ & $-92$ & $-70$ & 3\\
11 & 383 & 759 & $-201$ & $-86$ & $-65$ & 2\\
12 & 453 & 900 & $-201$ & $-82$ & $-60$ & 1\\
\bottomrule
\end{tabular}
\caption{Each of the three middle entries $a$ asserts that the
corresponding quantity in \eqref{eq:tests} is strictly below $2^a$.
The last column is $q=2n-5-M$.}\label{tab:bounds}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For each supplied file, \anc{verify.py} checks \eqref{eq:tests}
with the bounds in Table~\ref{tab:bounds}. Lemma~\ref{lem:box}
gives a nonzero word satisfying the equations of Section~\ref{sec:eq}
after the coordinate substitution. Normalize both columns of $V(a)$
by their common norm. The distance is at least $t+1$.

For the other inequality use $D_{00}$ on $t+1$ sites. Write its
scaled polynomial as $\sum_{ij}c_{ij}p_ip_j$ in numerator coordinates
and put $\delta=2^{200}$. Every coordinate changes by at most $\delta$,
so the total change is bounded by
\[
 \sum_{ij}|c_{ij}|\delta\bigl(|p_i|+|p_j|+\delta\bigr).
\]
In all eight cases the checker verifies that the absolute value at
the center exceeds this sum. Thus the all-zero projector on $t+1$
sites distinguishes the two words at the exact root.
\end{proof}

Call a nonzero solution \emph{regular} if the derivative of $F$ on
all $2(n+1)$ real coordinates has row rank $M$. Every certified root
is regular by the invertible minor in Lemma~\ref{lem:box}.

\begin{theorem}\label{thm:bound}
For $r\ge1$, a regular time-reversal-invariant solution at odd
length $n>2r$ satisfies $2n\ge3r(2r+1)+5$.
All eight codes realize the least odd length satisfying this inequality.
\end{theorem}

\begin{proof}
The kernel of the derivative contains four directions $a,ia,Ta,iTa$.
They change the scale or the choice of frame without changing the
plane. Collective rotations preserve detection and commute with $T$,
giving three more directions. At length 85 the count is particularly
tight. There are 172 real parameters and 165 independent equations.
The seven directions just listed account for the entire difference.

\newpage
To see independence, suppose an infinitesimal collective rotation sends
$a$ into its plane. As the rotation commutes with $T$, it also sends
$Ta$ into the plane. Its Hermitian generator $J$ is a sum of one-site
operators, so its compression is scalar. Invariance then puts the
whole plane in a single eigenspace of $J$. A nonzero such generator
is unitarily conjugate to a nonzero multiple of collective $J_z$.
On $\HH$ this has one distinct eigenvalue for each Dicke weight.
No eigenspace can contain a plane. This argument also rules out any
continuous stabilizer of an arbitrary detecting plane in $\HH$.

The seven directions are therefore independent. Rank-nullity gives
$2(n+1)-M\ge7$. Decreasing an odd length by two lowers $q=2n-5-M$
by four. Since every $q$ in Table~\ref{tab:bounds} lies between zero
and three, the odd lengths are sharp under the stated hypotheses.
\end{proof}

\section{A cost of extra rotational symmetry}\label{sec:turn}
The count above has a symmetry refinement. Here a rotation stabilizes
a plane if it preserves the subspace as a set. It need not fix the
logical words separately.

\begin{proposition}\label{prop:turn}
Under the hypotheses of Theorem~\ref{thm:bound}, a stabilizing
half-turn forces $q\ge r-1$. Two half-turns about perpendicular axes
force $q\ge3(r-1)$, or equivalently $n\ge 3r^2+3r+1$.
\end{proposition}
\begin{proof}
Normalize $a$. For a lift $g\in\SU$ of a stabilizing rotation write
$R=g^{\otimes n}|_{\HH}$. There is an $h\in\SU$ with $RV(a)=V(a)h$.
Indeed, if the first column has coefficients $(c,d)$ in this frame,
the second has coefficients $(-\bar d,\bar c)$ by time reversal.
The action on frame variations is $X\mapsto RXh^{-1}$ and is
unchanged on replacing $g$ by $-g$. It fixes $V(a)$.

The derivative of \eqref{eq:pauli} intertwines this action and the
action on its target. To see the latter, allow the $t-1$ Pauli
factors to be independent real linear combinations of $X,Y,Z$.
Permutation symmetry makes the resulting multilinear map symmetric
in its arguments. Thus the target is
\[
 \operatorname{Hom}_{\R}\bigl(\Sym^{2r-1}(\R^3),
           \operatorname{Herm}_0(2)\bigr),
\]
where the arguments rotate by the adjoint action of $g$ and the
traceless Hermitian values by the adjoint action of $h$.
The derivative is onto by regularity and Section~\ref{sec:eq}.

For a half-turn, $g^2=-I$, hence $R^2=-I$ and $h^2=-I$ since
$n$ is odd. The real trace on variations is zero. In fact, the
complexification of $\{V(w):w\in\HH\}$ is the full two-column
matrix space. The real space meets its multiple by $i$ only at zero
by antilinearity of $T$, and dimensions suffice. Its complexified
trace is $\tr(R)\overline{\tr(h)}=0$. This is the character of
the linear action on the space of frames, where $X$ itself need
not be square.

\newpage
Both adjoint rotations have eigenvalues $1,-1,-1$. On the target
the trace is
\[
  -\sum_{j=0}^{2r-1}(-1)^j(j+1)=r .
\]
Indeed, $j+1$ monomials use total degree $j$ in the two negative
directions. On the seven directions of Theorem~\ref{thm:bound} the
trace is $1-1-1=-1$. The scale is fixed, and conjugation of the
infinitesimal logical and physical rotations gives the two adjoint
representations. Subtracting traces on the target and on the seven
directions leaves trace $1-r$ on the $q$-dimensional quotient of
the kernel. An involution has absolute trace at most its dimension,
so $q\ge r-1$.

Two perpendicular half-turns generate a group of order four whose
three nonidentity elements are half-turns. Averaging on the quotient
gives a projection of trace $(q+3(1-r))/4\ge0$. Substituting
$M=3r(2r+1)$ gives the claimed length.
\end{proof}

In particular, the numerical expression proposed in \cite{Bond}
is a lower bound under these extra hypotheses. None of the eight
planes can have even one stabilizing half-turn, since $q<r-1$ in
every row. This conclusion allows other finite rotational symmetries.

\section{Local uniqueness beyond time reversal}\label{sec:local}
\begin{theorem}\label{thm:rigid}
For each of the certified planes of lengths 85 and 259, every
sufficiently close two-plane in $\HH$ of at least the same distance
is a collective rotation of the given plane.
\end{theorem}

\begin{proof}
We first work inside the time-reversal-invariant locus. At a regular
zero the implicit function theorem gives a solution manifold of real
dimension $2(n+1)-M$ for the first vector. Passing to planes removes
four dimensions. Indeed every nonzero vector of a fixed plane serves
as its first vector, and there is a smooth local choice by projecting
a fixed nonzero vector onto nearby planes. The solution manifold of
planes in this locus therefore has dimension $q+3$. The rotational
orbit has dimension three by the simple-spectrum argument. For
$q=0$ the rotation orbit is locally open in that manifold.

We must still exclude nearby solutions breaking time reversal.
Fix an orthonormal frame $V=V(a)$ of the certified plane $\CC$.
In a graph chart for the complex Grassmannian the tangent vectors
are pairs $(x,y)$ of vectors in $\CC^\perp\subset\HH$. They split
uniquely over $\R$ into
\[
 Z_+(w)=(w,Tw),\qquad Z_-(v)=(v,-Tv),\qquad
 w=(x-Ty)/2,\quad v=(x+Ty)/2 .
\]
The plus summand is the tangent to the time-reversal-invariant
planes. In these graph coordinates the first derivative of the
normalization matrix is zero, since both columns are horizontal.

\newpage
For each Hermitian Pauli product $P$, the derivative in direction $Z$
is $\tl(Z^\dagger PV+V^\dagger PZ)$. For even weight it vanishes
on $Z_+$ because compression is scalar on all the paired frames.
For odd weight it vanishes on $Z_-$. In detail, $TPT^{-1}=-P$
makes the two diagonal derivatives equal to
$2\operatorname{Re}\langle v,Pa\rangle$. This common scalar need
not vanish. The off-diagonal derivative is
\[
 \langle v,P Ta\rangle-\langle a,P Tv\rangle=0 .
\]
For the latter identity use
$\langle v,P Ta\rangle=\langle T(P Ta),Tv\rangle
=\langle Pa,Tv\rangle$. Therefore the derivative kernel splits
into its plus and minus parts. A minus component in the kernel has
zero derivative for every marginal compression difference and
cross term on $t$ sites.

\paragraph{A finite test for the minus component.}
For this test allow $v$ to range over all of $\HH$, using the same
real coordinate scaling as for $a$. Write $G_{uv}$ as in
Section~\ref{sec:eq}, using indices $i,j$ below to avoid ambiguity.
Take rows from the real and imaginary parts of
\begin{align*}
 G_{ij}(v,a)+G_{ij}(a,v)+G_{ij}(Tv,Ta)+G_{ij}(Ta,Tv),\\
 G_{ij}(v,Ta)-G_{ij}(a,Tv).
\end{align*}
These are the derivatives in the minus direction. Conjugating a row
only changes an imaginary sign. We also impose
$\operatorname{Im}\langle a,v\rangle=0$, necessary for a horizontal
vector. The checker \anc{normal.py} uses $i+j\le t$, keeps the
upper triangle for the first expression, and drops zero rows at
the center. A subset suffices for injectivity.

After positive row scalings let $A$ be this matrix at the integer
center. Each entry depends linearly on the center coordinates.
Let $c_i$ sum absolute coefficients over all entries of row $i$
in the free coordinates. Throughout the cube, the change $\Delta$
has absolute row sums at most $2^{200}c_i$. For an integer matrix
$W$ and power of two $D$ supplied by elimination, the checker verifies
\[
 \frac{\norm{WA-DI}+2^{200}\max_i\sum_j|W_{ij}|c_j}{D}<1 .
\]
The left side is at most $2^{-100}$ for the $199\times172$ matrix
at length 85 and $2^{-91}$ for the $571\times520$ matrix at length
259. Thus $W(A+\Delta)$ is invertible, and the minus kernel is zero.

In both examples $q=0$. The full derivative kernel is therefore the
three-dimensional orbit tangent. Choose independent real compression
equations whose derivatives have that common kernel. Their local zero
set is a three-dimensional manifold by the implicit function theorem.
It contains the rotation orbit, which is open there near the given
plane by the inverse function theorem. Every nearby solution of the
full system lies on this orbit.
\end{proof}

\newpage
\section{Reproducing the results}
\paragraph{Search.}
We sampled real and imaginary Dicke coordinates and minimized the
quadratic residuals together with a normalization constraint by
Levenberg--Marquardt iteration. We selected free columns by pivoted
QR, refined on that slice and rounded the centers to integers in
units of $2^{-320}$. The resulting vectors specify boxes. Using the
rounded vectors as if they were exact codewords would lose the
error-correction guarantee.

\paragraph{Checks.}
The \anc{anc/} directory contains the eight sets of integer data
and the verification programs. The fields \anc{photons}, \anc{losses},
\anc{center} and \anc{free} are $n,t,p$ and the zero-based coordinate
list. The fields \anc{bits}, \anc{radius\_bits} and \anc{inverse\_bits}
give the three precisions $320,120,144$. From that directory use
Python 3.10 or later with its standard library and assertions enabled.
\begin{quote}\small\ttfamily
python -I -B verify.py spin-85.json\\
python -I -B verify.py\\
python -I -B normal.py spin-85.json spin-259.json\\
python -I -B independent.py spin-85.json\\
python -I -B pauli\_qr.py spin-85.json
\end{quote}
The second command checks all of Table~\ref{tab:bounds}. Large
instances can take several minutes. The third checks
Theorem~\ref{thm:rigid} together with the existence results.
The last two provide alternative checks for any selected file.
One begins with the full marginal system and eliminates redundant
rows. The other works with Pauli products and a different approximate
inverse. All use the same center and free coordinates.

\paragraph{Scope of formal verification.}
The accompanying Lean 4.36.0 files use Mathlib 4.36.0.
With the dependencies available, run \anc{lake build} in \anc{anc/}.
In \anc{Contraction.lean}, the theorem \anc{quadratic\_root}
proves existence and uniqueness given abstract
norm bounds. The file \anc{Geometry.lean} verifies conditional
linear-algebra and trace implications, including the dimension
inequality given a surjection and an injection into its kernel.
The physical reductions, numerical certificates, identification of
the symmetry actions and local geometric argument are outside Lean.

\paragraph{Authorship and use of AI.}
Dylan Souvage directed this project. OpenAI Codex designed and ran
the searches, developed the proofs, implemented the checkers and
Lean lemmas, reviewed the literature and drafted the paper.
A separate Codex session implemented alternative replays.
Kiro Crew reviewed symmetry arguments and related work. In particular,
GPT-5.6 Luna checked the odd-weight derivative and the target character.
Gemini was consulted about dimension counting. No human mathematical
review is claimed.

\paragraph{Open question.}
Can a shorter code be singular in the paired equations, or can
a shorter symmetric plane avoid time reversal altogether?
The local tests do not compare disjoint components of the solution
set. Even lengths also lie outside the paired parametrization.

\newpage
\section*{Relation to length bounds}
For the eight error counts studied here the reduction from the proposed
formula is $6,6,8,10,12,12,14,16$ qubits. For the first five entries
this also compares two explicit existence certificates. For the last
three it compares the lengths with a proposed formula. The eight
examples do not establish an infinite family with a given asymptotic
constant.

The rank hypothesis in Theorem~\ref{thm:bound} distinguishes it from
bounds that apply to every symmetric code. Zhang and Chen \cite{ZC}
prove quadratic growth in distance for fixed logical and local dimensions.
Barg \cite{Barg} obtains a Hamming-type bound without a time-reversal
hypothesis. Petkov \cite{Petkov} studies exclusions at distances six
and eight. Our distance statements concern the particular planes
specified by the certificates. Ruling out all shorter competitors
would require a different argument.


\begin{thebibliography}{99}
\small\raggedright
\setlength{\itemsep}{5pt}
\bibitem{AAB} Arda Aydin, Max A. Alekseyev and Alexander Barg.
\emph{A family of permutationally invariant quantum codes}.
\href{https://arxiv.org/abs/2310.05358}{arXiv:2310.05358}.
\bibitem{Barg} Alexander Barg.
\emph{On the minimum length of permutation-invariant codes}.
\href{https://arxiv.org/abs/2612.37222}{arXiv:2612.37222}.
\bibitem{Bond} Liam J. Bond, Ji\v{r}\'{i} Min\'{a}\v{r}, M\={a}ris Ozols,
Arghavan Safavi-Naini and Vladyslav Visnevskyi.
\emph{Permutation-invariant codes: a numerical study and qudit constructions}.
\href{https://arxiv.org/abs/2603.10981}{arXiv:2603.10981}.
\bibitem{GMSJ} Argyris Giannisis Manes, Mahadevan Subramanian and Liang Jiang.
\emph{Optimal two-mode bosonic loss codes from finite group symmetry}.
\href{https://arxiv.org/abs/2610.00561}{arXiv:2610.00561}.
\bibitem{KL} Emanuel Knill and Raymond Laflamme.
\emph{A theory of quantum error-correcting codes}.
\href{https://arxiv.org/abs/quant-ph/9604034}{arXiv:quant-ph/9604034}.
\bibitem{Petkov} Samuil Petkov.
\emph{Minimal-length permutation-invariant qubit codes at distances six and eight}.
\href{https://hexagonmath.org/2612.05956v1}{hexagon:2612.05956v1}.
\bibitem{Zfinite} Yuxuan Zhang.
\href{\zbase finite-certificates-symmetric-quantum-codes/}{\emph{Finite certificates and a strict asymptotic length bound for permutation-invariant quantum codes}}.
Working paper, version 1.2, December 11, 2026.
\bibitem{Z59} Yuxuan Zhang.
\href{\zbase a-59-qubit-code-for-four-errors/}{\emph{A 59-qubit permutation-invariant code correcting four arbitrary errors}}.
Working paper, version 1.0, December 13, 2026.
\bibitem{ZC} Yu-Xuan Zhang and Jing-Ling Chen.
\emph{Optimal lengths of permutation-invariant quantum codes}.
\href{https://arxiv.org/abs/2612.00683}{arXiv:2612.00683}.
\end{thebibliography}
\end{document}